\documentclass[11pt]{amsart}

\usepackage{amssymb,amsmath,amsfonts,amsthm}
\usepackage{xcolor,url,tikz}
\usepackage{hyperref}
\definecolor{darkblue}{rgb}{0,0,0.7}
\definecolor{darkred}{rgb}{0.68,0,0}
\definecolor{darkgreen}{rgb}{0,.28,0}
\definecolor{magenta}{rgb}{.36,0,.36}
\hypersetup{colorlinks=true,citecolor=darkblue,linkcolor=darkblue,
  urlcolor=magenta,pdfauthor={Igor Pak},
  pdftitle={How long is a short Rogers--Ramanujan bijection?}}
\newcommand{\darkblue}{\color{darkblue}}
\newcommand{\darkred}{\color{darkred}}
\newcommand{\darkgreen}{\color{darkgreen}}
\newcommand{\defn}[1]{\emph{\darkblue #1}}
\newcommand{\defna}[1]{\emph{\darkred #1}}
\newcommand{\defng}[1]{\emph{\darkgreen #1}}

\makeatletter
\def\th@plain{\thm@notefont{}\itshape}
\def\th@definition{\thm@notefont{}\normalfont}
\makeatother
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\numberwithin{equation}{section}
\numberwithin{figure}{section}

\def\.{\hskip.06cm}
\def\ts{\hskip.03cm}
\def\zz{\mathbb Z}
\def\la{\lambda}
\def\vp{\varphi}
\def\cA{\mathcal A}
\def\cB{\mathcal B}
\def\cC{\mathcal C}
\def\cH{\mathcal H}
\def\cX{\mathcal X}
\def\al{\alpha}
\def\be{\beta}
\def\ga{\gamma}
\def\ol{\overline}
\title[How long is a short Rogers--Ramanujan bijection?]
{How long is a short Rogers--Ramanujan bijection?}
\author[\ts Igor Pak]{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA, Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}
\date{January 1, 2027}

\begin{document}

\begin{abstract}
We prove that the Bressoud--Zeilberger bijection for the first
Rogers--Ramanujan identity takes~$\exp\bigl(\Omega(\sqrt n)\bigr)$
iterations in the worst case on partitions of~$n$.  We construct
partitions for which the algorithm begins by solving the Tower of
Hanoi with moves between adjacent pegs.
We also give elementary bounds on the number of iterations in
Zagier's proof of Fermat's two squares theorem.
\end{abstract}
\maketitle

\vskip-1.5cm

\section{Introduction}\label{s:intro}

\subsection{Main result}
How many steps does the \defna{involution principle} take?
Suppose two involutions on a finite set of signed objects reverse signs
away from their fixed points, and all fixed points are positive.
Starting at a fixed point of one involution, apply the two involutions
alternately, beginning with the other.  A parity argument shows that
we reach a fixed point of the other involution.  It tells us little
about the length of the path.

Consider the \defng{first Rogers--Ramanujan identity} in MacMahon's
formulation~\cite{Mac16}.  Let~$\cA_n$ be the set of partitions of~$n$
with successive parts differing by at least two, and let~$\cC_n$ be
the set of partitions of~$n$ into parts~$\equiv\pm1\pmod 5$.  Then
\[
                 |\cA_n|\ =\ |\cC_n|\ts.
\]
Bressoud and Zeilberger~\cite{BZ82} gave a bijection from~$\cC_n$
to~$\cA_n$ in a three-page paper entitled \emph{A short
Rogers--Ramanujan bijection}.  Let~$T(n)$ be the largest number of iterations of their
map~$\psi\vp$ over all~$\la\in\cC_n$.

\smallskip
\begin{thm}\label{thm:main}
For every~$n\ge 256$, we have
\[
              T(n)\ \ge\ 3^{\lfloor\sqrt n/8\rfloor-1}\,-\,1\ts.
\]
\end{thm}

\smallskip
Our motivation comes from~\cite[Exercises~8.4.5 and~8.4.7]{Pak06}.
The first asks for an exponential lower bound for a different
Rogers--Ramanujan bijection.  The second asks for the running time
of an algorithm implicit in Zagier's one-sentence proof of Fermat's
two squares theorem~\cite{Zag90}.  In both problems we follow the
path from a fixed point.  Our path for the short bijection
visits all~$3^m$ configurations of the Tower of Hanoi on~$m$ disks,
where~$m=\lfloor\sqrt n/8\rfloor-1$.

\smallskip
\subsection{Prior work}\label{ss:prior}
Garsia and Milne introduced the involution principle~\cite{GM81a}
to give the first bijective proof of the Rogers--Ramanujan
identities~\cite{GM81b}.  In~\cite[Exercises~8.4.4 and~8.4.5]{Pak06}
we proposed combining Schur's involution, a bijective proof of the
Jacobi triple product and Vahlen's involution, and asked for a lower
bound of~$\exp(n^\epsilon)$, for some~$\epsilon>0$.  See
also~\cite[$\S$3.2]{Pak18}.  This question remains open.
Theorem~\ref{thm:main} answers its analogue for~\cite{BZ82}.

The choice of involutions matters.  As in Garsia--Milne, one of
the two involutions in~\cite{BZ82} proves the Jacobi triple product
identity.  Bressoud and Zeilberger simplified the other involution,
cf.~\cite[Exercise~7.2.6 and notes to~$\S$7]{Pak06}.
They later explained the connection with Bressoud's analytic
proof~\cite{Bre83} and generalized their construction~\cite{BZ89}.
Even for the first identity, the two maps differ.  For example,
the 1982 bijection sends~$(9,1)$ to~$(8,2)$, while the 1989 bijection
sends it to~$(6,3,1)$, see~\cite[pp.~42, 73--74]{BZ89}.

Boulet and the author~\cite{BP06} used symmetries of a generalization
of Dyson's rank to prove Schur's identity.  This proof takes~$O(n)$
iterations, see~\cite[$\S$3.2]{Pak18}.  In~\cite{Pak27} we give a
direct bijective proof of a two-variable refinement of Ramanujan's
identity.  Neither proof follows the path in~\cite{BZ82}.

O'Hara~\cite{OHa84,OHa88} studied the number of steps in a family of
partition bijections.  Konvalinka and Pak~\cite[Thm.~3.7]{KP09}
gave examples requiring~$\exp\bigl(\Omega(n^{1/3})\bigr)$ steps.
For a different class of examples, they showed how to compute the
same map without following the entire path, see~\cite[Thm.~3.11]{KP09}.
Ekhad and Zeilberger~\cite{EZ25} studied path lengths for random
matchings in the involution principle.  Here we count iterations of
one prescribed algorithm.  Our lower bound leaves open the possibility
of a faster way to compute its output.

For a prime~$p\equiv1\pmod4$, Shiu~\cite[p.~21]{Shi96} studied the orbits
of the involutions of Heath-Brown and Zagier~\cite{HB84,Zag90}.
He gave the lower bound below and expressed the size of the set
of triples as a divisor sum.  Lerner~\cite{Ler10} used twice this sum
to bound the sum of the partial quotients in a period of the continued
fraction of~$(\sqrt p-1)/2$.
Malter, Schleicher and Zagier~\cite[$\S\S$6--7]{MSZ13} described the
alternating path explicitly.
Shiu~\cite{Shi96} and Chan~\cite{Cha24} showed how to skip portions of
this path.  Mar\'{\i}n~\cite[Cor.~12]{Mar26} gave a continued fraction formula
for the length of every orbit.

\smallskip
\subsection{Paper structure}
We start with the two involutions of Bressoud and Zeilberger in
Section~\ref{s:bz}.  In Section~\ref{s:hanoi}, we encode the Tower
of Hanoi by partitions and prove Theorem~\ref{thm:main}.
We conclude in Section~\ref{s:zagier} with the analysis of Zagier's
algorithm, answering Exercise~8.4.7 in~\cite{Pak06}.

\medskip
\section{The Bressoud--Zeilberger bijection}\label{s:bz}

\subsection{Two sets of fixed points}
For a partition~$\la=(\la_1,\ldots,\la_t)$, where
$\la_1\ge\ldots\ge\la_t>0$, write~$\ell(\la)=t$ and
$|\la|=\la_1+\ldots+\la_t$.  We take~$\ell(\varnothing)=|\varnothing|=0$.
For~$n\ge1$, let~$\cB_n$ be the set of partitions~$\la$ of~$n$ with
$\la_t\ge t$.  The map
\[
  \la\ \longmapsto\ \bigl(\la_i+t+1-2i\bigr)_{i=1}^t
\]
is a bijection from~$\cB_n$ to~$\cA_n$.

Following~\cite[pp.~313--314]{BZ82}, consider the set
\[
  \cX_n\ =\ \biggl\{(j\ts;\la)\,:\ j\in\zz,\quad
                 \frac{j(5j-1)}2\,+\,|\la|\ts=\ts n\biggr\}.
\]
The involutions~$\vp$ and~$\psi$ in~\cite{BZ82} act on the complements
of~$\{0\}\times\cB_n$ and~$\{0\}\times\cC_n$, respectively.
We extend each by the identity on the omitted set.  Every nontrivial move changes~$j$ by~$\pm1$,
and thus reverses the sign~$(-1)^j$.
Starting at~$(0\ts;\la)$, where~$\la\in\cC_n$, iterate~$\psi\vp$
until reaching~$(0\ts;\mu)$ with~$\mu\in\cB_n$.

Draw an edge for each two-cycle, colored by the involution.
The component of~$(0\ts;\la)$ is a path,
possibly a single vertex.  Both ends have~$j=0$, so the path has
even length.  If the path is nontrivial, its first edge is
a~$\vp$-edge and its last a~$\psi$-edge.  In either case the endpoint
is fixed by~$\vp$.  Reversing the path gives the inverse bijection.

\smallskip
\subsection{The two involutions}\label{ss:rules}
We recall only the cases of~\cite[p.~314]{BZ82} used below.
All formulas use the old value of~$j$.  After each move, decrease~$j$
by one, omit zero parts and reorder.  The reverse moves follow by
involutivity.

\smallskip
\noindent
{\bf The involution~$\vp$.}
For~$(j\ts;\la)\in\cX_n$ let~$t=\ell(\la)$, set~$\la_i=0$ for~$i>t$
and define
\[
 a\ =\ \min\{i\ge1\,:\,2j+i>\la_i\},\qquad
 u\ =\ 2j+a-\la_a\ts.
\]
We use only the case~$a,u\le t$.  If~$\la_a+\la_u<t+5j$, let
\begin{equation}\label{eq:phi}
 h\ =\ \max\bigl\{k\le a+2j-2\,:\,
          k+\la_{a+2j-1-k}\le t+5j-2\bigr\}\ts.
\end{equation}
Subtract one from each part and insert two parts~$h$ and~$t+5j-3-h$.

\smallskip
\noindent
{\bf The involution~$\psi$.}
Let~$q$ be the number of parts divisible by five, and
let~$M_i$ be the largest part congruent to~$i$ modulo five,
for~$i=0,2,3$.  Set~$M_i=0$ if there is no such part.

\smallskip
\noindent
\emph{Case~I(a).} \ If~$q+j>0$ and~$5(q+j)-3\ge M_2$,
subtract five from every part divisible by five and insert a
part~$5(q+j)-3$.

\smallskip
\noindent
\emph{Case~II(a).} \ If~$q+j\le0$, $M_2=0$ and
$M_3+5j-3\ge M_0$, replace~$M_3$ by~$M_3+5j-3$.

\smallskip
Divide the multiples of five by five and draw the corresponding
Young diagram.  Case~I(a) removes its first column.  Case~II(a)
changes a single part.  This suggests recording disks by columns
on one peg and by parts on the other two.

\medskip
\section{The Tower of Hanoi}\label{s:hanoi}

\subsection{Three pegs in a row}
Consider~$m$ disks numbered~$1,\ldots,m$ from smallest to largest,
and three pegs~$A,B,C$ in this order.  A move transfers the top disk
to a neighboring peg.  A larger disk may never lie on a smaller disk.
We call these \defn{$AB$-moves} and \defn{$BC$-moves}, in either
direction.  See~\cite{SGS44,Sto94}.

\smallskip
\begin{lemma}\label{lem:hanoi}
The graph~$\cH_m$ of legal moves is a path on~$3^m$ vertices,
from all disks on~$A$ to all disks on~$C$.  The two kinds of moves
alternate along the path.
\end{lemma}

\begin{proof}
Each assignment of the disks to the pegs determines their order.
Fixing the largest disk gives three copies of~$\cH_{m-1}$.
To move this disk between~$A$ and~$B$, all smaller disks must
be on~$C$.  To move it between~$B$ and~$C$, they must be on~$A$.
Thus the three paths join end to end.  This proves the first claim
by induction, starting with the path~$A,B,C$ for~$m=1$.
For each pair of neighboring pegs there is at most one
legal move, proving the second claim.
\end{proof}

\smallskip
For every configuration~$S$ we construct two states~$U(S)$ and~$V(S)$
interchanged by~$\vp$.  An $AB$-move gives a~$\psi$-edge between the two $V$-states,
and a $BC$-move gives one between the two $U$-states.  For the first
three configurations~$S,S',S''$, the algorithm starts with
\begin{equation}\label{eq:path}
 U(S)\ \xrightarrow{\ \vp\ }\ V(S)\
 \xrightarrow{\ \psi\ }\ V(S')\ \xrightarrow{\ \vp\ }\ U(S')\
 \xrightarrow{\ \psi\ }\ U(S'')\ts.
\end{equation}

\smallskip
\subsection{From disks to parts}\label{ss:disks}
Fix a configuration~$S$.  Let~$b,c$ be the numbers of disks
on~$B,C$, respectively.  For each disk~$i$, let~$b_i,c_i$ count
the \emph{larger} disks on~$B,C$, respectively.  Let
\[
                        j\ =\ -b-2c\ts.
\]
Define the \defn{label} of disk~$i$ according to its peg by
\begin{equation}\label{eq:labels}
 \begin{aligned}
  A\ :\quad \al_i\ &=\ 3m+2-i\,+\,2(b_i+c_i)\ts,\\
  B\ :\quad \be_i\ &=\ 3(m-i)+2\,+\,b_i\ts,\\
  C\ :\quad \ga_i\ &=\ 3(m-i)+1\,-\,2c_i\ts.
 \end{aligned}
\end{equation}
On each peg the labels are positive and strictly decrease from top
to bottom.  For~$C$, this follows from~$c_i\le m-i$ and
$c_i-c_k\le k-i$ for~$i<k$.

Let~$\nu$ be the partition with \emph{column heights}~$\al_i$
for the disks on~$A$.  Let~$E=E(S)$ be the partition with parts
\begin{equation}\label{eq:parts}
  5\nu_k+1\quad(1\le k\le\ell(\nu)),\qquad
  5\be_i+3\quad(i\text{ on }B),\qquad
  5\ga_i\quad(i\text{ on }C)\ts.
\end{equation}
Thus the three pegs correspond to three residue classes modulo five.
Write~$\ol E$ for the partition obtained by subtracting one from
each part of~$E$.  The next lemma explains the choice of labels
in~\eqref{eq:labels}.

\smallskip
\begin{lemma}\label{lem:move}
A legal move leaves the labels of all stationary disks unchanged.
For a move to the right, write primes for the new labels and
evaluate~$j$ before the move.  Then
\begin{equation}\label{eq:move}
   A\to B\ :\quad \be_i'\ =\ \al_i+j-2\ts,\qquad
   B\to C\ :\quad \ga_i'\ =\ \be_i+j\ts.
\end{equation}
\end{lemma}

\begin{proof}
Larger disks keep their labels.  For~$A\to B$, all~$i-1$ smaller
disks are on~$C$, so their labels are unchanged.
Now~$b=b_i$ and~$c=c_i+i-1$, giving the first equality
in~\eqref{eq:move}.  For~$B\to C$, all smaller disks are on~$A$,
so the sums~$b_k+c_k$ for~$k<i$ are unchanged.  Now~$b=b_i+1$
and~$c=c_i$, giving the second equality.  Reversing the moves
proves the first claim in both directions.
\end{proof}

\smallskip
\subsection{The two states}\label{ss:states}
We add copies of~$x$ and~$1$ to~$E$ to ensure that~$\vp$ subtracts
one from every part of~$E$ and inserts two prescribed parts.
For~$m\ge1$, choose integers~$x,r,Z_0$ satisfying
\begin{equation}\label{eq:parameters}
 x\ =\ 5m+4\ts,\qquad
 x+4m+1\ \le\ r\ \le\ x+4m+5\ts,\qquad
 Z_0\ \ge\ 31m\ts,\quad Z_0\equiv2\pmod5\ts.
\end{equation}
For every configuration~$S$, let
\begin{equation}\label{eq:s}
 Z\ =\ Z_0-5c\ts,\qquad
 s\ =\ x+Z+1-5j-r-\ell(E)\ts.
\end{equation}
We use exponents to denote multiplicities and combine parts in
decreasing order.  Define
\begin{equation}\label{eq:UV}
 \begin{aligned}
 U(S)\ &=\ \bigl(j\ts;\,x^r,E,1^s\bigr)\ts,\\
 V(S)\ &=\ \bigl(j-1\ts;\,Z-1,(x-1)^{r+1},\ol E\bigr)\ts.
 \end{aligned}
\end{equation}
For now we work on the union of the sets~$\cX_n$.  We will choose
$r$ and~$Z_0$ to give the desired weight~$n$.

\smallskip
\begin{lemma}\label{lem:phi}
For every configuration~$S$, we have~$s>0$ and~$\vp U(S)=V(S)$.
\end{lemma}

\begin{proof}
By~\eqref{eq:labels} and~\eqref{eq:parts}, all parts of~$E$ are
at most~$20m$.  Indeed, $\nu_1\le m$ when~$\nu\ne\varnothing$,
$\be_i\le4m-2$ and~$\ga_i\le3m-2$.  Also,
\[
 \ell(E)\ \le\ 3m+1+3(b+c)\ \le\ 6m+1\ts,
\]
since~$\ell(\nu)\le 3m+1+2(b+c)$.  Now~$Z\ge26m$,
so~$s\ge16m-5>0$.

Write~$U(S)=(j\ts;\la)$ as in~\eqref{eq:UV}, and let~$t=r+\ell(E)+s$
and~$d=x-2j$.  Since
\[
 d-\ell(E)\ \ge\ 2m+3-b+c\ >\ 0\ts,\qquad d<r\ts,
\]
we have~$\la_d=\la_{d+1}=x$.
Thus~$a=d+1$ and~$u=1$ in the definition of~$\vp$.
Since~$\la_1\le Z$ and~$t+5j=x+Z+1$, we have
\[
    \la_a+\la_u\ \le\ x+Z\ <\ t+5j\ts.
\]
In~\eqref{eq:phi}, the largest candidate~$k=a+2j-2=x-1$
satisfies~$x-1+\la_1\le t+5j-2$.  The two new parts are
therefore~$x-1$ and~$Z-1$, as desired.
\end{proof}

\smallskip
\begin{lemma}\label{lem:psi}
If~$S$ and~$S'$ are joined by an $AB$-move, then
$\psi V(S)=V(S')$.  If they are joined by a $BC$-move, then
$\psi U(S)=U(S')$.
\end{lemma}

\begin{proof}
Since~$\psi$ is an involution, it suffices to check moves to the right.
Both decrease~$j$ by one.  Note that~$Z-1\equiv1$ and~$x-1\equiv3$
modulo five.

Suppose disk~$i$ moves from~$A$ to~$B$.  In~$V(S)$ the multiples
of five are precisely the parts~$5\nu_k$.  Thus~$q=\ell(\nu)=\al_i$,
since disk~$i$ is on top.  The parts~$\equiv2\pmod5$ are precisely
the parts~$5\be_k+2$ for disks on~$B$.  By~\eqref{eq:move},
\[
  5\bigl(q+(j-1)\bigr)-3\ =\ 5(\al_i+j-2)+2\ =\ 5\be_i'+2\ts.
\]
This is positive and exceeds every old part in this residue class,
since disk~$i$ becomes the top disk on~$B$.  Case~I(a) of~$\psi$
therefore applies.  Subtracting five from the multiples of five
deletes the first column of~$\nu$, of height~$\al_i$.  The new part
records disk~$i$ on~$B$.  Since~$c$ is unchanged, so is~$Z$.
This gives~$V(S')$.

Suppose next that disk~$i$ moves from~$B$ to~$C$.  In~$U(S)$
we have~$q=c$, $q+j=-b-c\le0$, $M_2=0$ and~$M_3=5\be_i+3$.
By~\eqref{eq:move},
\[
             M_3+5j-3\ =\ 5(\be_i+j)\ =\ 5\ga_i'\ >\ M_0\ts,
\]
where the inequality follows since disk~$i$ becomes the top disk
on~$C$.  Case~II(a) replaces~$5\be_i+3$ by~$5\ga_i'$.
Finally, $\ell(E)$ is unchanged and~$Z$ decreases by five, so~$s$
is unchanged by~\eqref{eq:s}.  This gives~$U(S')$.
\end{proof}

\smallskip
\subsection{Proof of Theorem~\ref{thm:main}}
Let~$S_0$ have all disks on~$A$.  The column heights of~$\nu$
are~$3m+1,3m,\ldots,2m+2$.  Thus~$E_0=E(S_0)$ has
$2m+2$ parts~$5m+1$ and one part~$5i+1$ for each~$1\le i<m$.
In particular,
\[
 \ell(E_0)\ =\ 3m+1\ts,\qquad
 |E_0|\ =\ 5\sum_{i=1}^m(3m+2-i)+3m+1
        \ =\ \frac{25m^2+21m+2}{2}\ts.
\]

Let~$m=\lfloor\sqrt n/8\rfloor-1\ge1$ and~$x=5m+4$.
For~$r$ in~\eqref{eq:parameters}, let
\[
       s_0\ =\ n-rx-|E_0|\ts,\qquad
       Z_0\ =\ r+\ell(E_0)+s_0-x-1\ts.
\]
Increasing~$r$ by one changes~$Z_0$ by~$1-x\equiv2\pmod5$.
Thus exactly one of the five choices gives~$Z_0\equiv2\pmod5$.
Since~$n\ge64(m+1)^2$, $rx\le45(m+1)^2$ and
$|E_0|\le13(m+1)^2$, we have
\[
       s_0\ \ge\ 6(m+1)^2\ \ge\ 24m\ts,\qquad
       Z_0\ \ge\ s_0+7m\ \ge\ 31m\ts.
\]

By construction, $U(S_0)=(0\ts;\la)$ with~$\la\in\cC_n$.
Let~$S_0,S_1,\ldots,S_{3^m-1}$ be the path in
Lemma~\ref{lem:hanoi}.  By Lemmas~\ref{lem:phi} and~\ref{lem:psi},
\[
 (\psi\vp)^k\,U(S_0)\ =\
 \begin{cases}
    U(S_k), & k\ \text{even},\\
    V(S_k), & k\ \text{odd},
 \end{cases}
 \qquad 0\le k\le 3^m-1\ts.
\]
Indeed, the first move is an $AB$-move, and the moves alternate
as in~\eqref{eq:path}.  All these states belong to~$\cX_n$ since
both involutions preserve the weight.  The initial partition
has length greater than one and smallest part one, so~$\la\notin\cB_n$.
For~$k>0$, at least one disk is off~$A$, so the first coordinate is
negative.  Thus the algorithm makes at least~$3^m-1$ iterations, as
claimed. \hfill$\square$

\smallskip
\begin{ex}\label{ex:two}
Let~$n=576$, so~$m=2$, $x=14$, $r=23$ and~$Z_0=197$.
The numbers on the disks are their labels in~\eqref{eq:labels}.
Below each configuration we list the pegs of the smaller and larger
disks, in this order.
\[
\begin{tikzpicture}[x=1pt,y=1pt]
  \foreach \pos/\smpeg/\lgpeg/\smval/\lgval/\pair in
    {0/0/0/7/6/AA, 1/1/0/5/6/BA, 2/2/0/4/6/CA,
     3/2/1/4/2/CB, 4/1/1/6/2/BB, 5/0/1/9/2/AB,
     6/0/2/9/1/AC, 7/1/2/5/1/BC, 8/2/2/2/1/CC}{
    \begin{scope}[shift={({51*\pos},0)}]
      \draw[line width=.65pt] (-20,0) -- (20,0);
      \foreach \peg in {-13,0,13}
        \draw[line width=.65pt] (\peg,0) -- (\peg,22);
      \node[fill=darkblue,text=white,rounded corners=1pt,inner sep=0pt,
            minimum width=12pt,minimum height=9pt,font=\scriptsize\bfseries]
            at ({13*(\lgpeg-1)},5) {\lgval};
      \ifnum\smpeg=\lgpeg\relax\def\level{15}\else\def\level{5}\fi
      \node[fill=darkred,text=white,rounded corners=1pt,inner sep=0pt,
            minimum width=9pt,minimum height=9pt,font=\scriptsize\bfseries]
            at ({13*(\smpeg-1)},\level) {\smval};
      \node at (0,-10) {$\pair$};
      \ifnum\pos<8\relax\node at (25.5,-10) {$\to$};\fi
    \end{scope}
  }
\end{tikzpicture}
\]
Initially the column heights are~$7,6$, so~$\nu=(2^6,1)$.
The smaller disk has label~$7$ on~$A$, then~$5$ on~$B$ and~$4$ on~$C$.
The first two iterations give
\[
 \bigl(0\ts;\,14^{23},11^6,6,1^{182}\bigr)
 \ \xrightarrow{\ \psi\vp\ }\
 \bigl(-2\ts;\,196,27,13^{24},5^6\bigr)
 \ \xrightarrow{\ \psi\vp\ }\
 \bigl(-2\ts;\,20,14^{23},6^6,1^{187}\bigr)\ts.
\]
\end{ex}

\medskip
\section{Zagier's two squares algorithm}\label{s:zagier}

\subsection{The algorithm}
Let~$p=4m+1$ be prime.  Consider the involutions~$\al$ and~$\be$
of Heath-Brown and Zagier~\cite{HB84,Zag90} on the set
\[
  \cX(p)\ =\ \bigl\{(x,y,z)\in\zz_{>0}^3\,:\ x^2+4yz=p\bigr\}\ts.
\]
Here~$\al(x,y,z)=(x,z,y)$ and
\[
 \be(x,y,z)\ =\
 \begin{cases}
   (x+2z,z,y-x-z), & x<y-z,\\
   (2y-x,y,x-y+z), & y-z<x<2y,\\
   (x-2y,x-y+z,y), & x>2y\ts.
 \end{cases}
\]
Indeed, $x=y-z$ would give~$p=(y+z)^2$, while~$x=2y$ would give
$4\mid p$.  Starting at~$(1,1,m)$, iterate~$\be\al$ until~$y=z$.
This gives~$p=x^2+(2y)^2$.  Let~$T_{\rm Z}(p)$ be the number of iterations.

\smallskip
\begin{thm}\label{thm:zagier}
For every prime~$p=4m+1$, we have
\[
 r\ :=\ \left\lfloor\frac{\sqrt p-1}{2}\right\rfloor
 \ \le\ T_{\rm Z}(p)\ \le\ 2\sqrt m\,\bigl(1+\log\sqrt m\bigr)^2\ts.
\]
Moreover, $T_{\rm Z}(p)=r$ if and only if~$p=(2r+1)^2+4$.
For an $N$-bit prime~$p$, the algorithm takes~$2^{N/2+O(\log N)}$
bit operations.
\end{thm}

\smallskip
The lower bound and the equality condition are due to
Shiu~\cite[p.~21]{Shi96}.  We include the short proof.

\smallskip
\subsection{Proof of Theorem~\ref{thm:zagier}}
The only fixed point of~$\be$ is~$(1,1,m)$, since~$x=y$
gives~$p=x(x+4z)$.  As in Section~\ref{s:bz}, draw an edge
for every two-cycle of either involution.  For~$p>5$, the component
of~$(1,1,m)$ is a path starting with an~$\al$-edge and ending with
a~$\be$-edge at a fixed point of~$\al$.  Number the vertices from
zero.  The product~$\be\al$ visits the even vertices in order,
then the odd vertices in reverse order.  Thus Shiu's
\defn{principal orbit} has length~$2T_{\rm Z}(p)+1\le|\cX(p)|$.
His product~$\al\be$ reaches the same endpoint one step later.
For~$p=5$, we have~$T_{\rm Z}(p)=0$.

The first~$r+1$ triples, including the initial triple, are
\[
       a_j\ =\ \bigl(2j+1,1,m-j(j+1)\bigr)\ts,
       \qquad 0\le j\le r\ts.
\]
Indeed, for~$j<r$ we have~$(j+1)(j+2)\le r(r+1)<m$,
so the first case of~$\be$ gives~$\be\al(a_j)=a_{j+1}$.
The last coordinate is greater than one for~$j<r$, and equals
one at~$j=r$ precisely when~$p=(2r+1)^2+4$.

For the upper bound, write~$x=2j+1$, where~$0\le j\le r$.  Since~$yz=m-j(j+1)$, we have
\[
       |\cX(p)|\ =\ \sum_{j=0}^r \tau\bigl(m-j(j+1)\bigr)\ts,
\]
where~$\tau(k)$ counts the positive divisors of~$k$.
Let~$d=\min\{y,z\}\le\sqrt m$, and denote by~$\rho(d)$ the number
of roots of~$j(j+1)\equiv m\pmod d$.  For each prime~$\ell\mid d$
there are at most two roots modulo~$\ell$.  Each is simple, since
$(2j+1)^2\equiv p\not\equiv0\pmod\ell$, and thus lifts uniquely
to every power of~$\ell$.  By the Chinese remainder theorem,
$\rho(d)\le\tau(d)$.  Each pair~$(j,d)$ gives at most two
ordered pairs~$(y,z)$.  Thus, since~$r<\sqrt m$,
\[
 |\cX(p)|\ \le\ 2\sum_{d\le\sqrt m}\rho(d)
 \left(\frac rd+1\right)
 \ \le\ 4\sqrt m\sum_{d\le\sqrt m}\frac{\tau(d)}d
 \ \le\ 4\sqrt m\left(\sum_{a\le\sqrt m}\frac1a\right)^2,
\]
where the last inequality follows by writing~$d=ab$.  The sum in
parentheses is at most~$1+\log\sqrt m$.  Thus
$T_{\rm Z}(p)=O(\sqrt p\,\log^2 p)$.  The bit bound follows since each
iteration uses a bounded number of additions, subtractions and
comparisons of $O(N)$-bit integers. \hfill$\square$

\bigskip
\textcolor{blue}{
\subsection*{AI disclaimer}
Except for this disclaimer,
this paper is fully written by ChatGPT-6 Pro in response to a series of 
prompts.  The author made no mathematical contribution to the paper,
made no effort to check the validity of the results, and takes
no credit for obtaining them.  Still, we find the results amusing
enough to be widely available.  
}
\end{document}